\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,textwidth=15.5cm,top=2.6cm,bottom=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage{microtype}
\usepackage{mathtools}
\usepackage{esint}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\setlist{nosep}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}

\newcommand{\BO}{\mathrm{BO}}
\newcommand{\BA}{\mathrm{BA}}
\newcommand{\BMOtwo}{\mathrm{BMO}_{\beta}}

\newcommand{\esssup}{\operatorname*{ess\,sup}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}

\title{\bfseries Hankel Operators on Weighted Bergman Spaces with Regular B\'ekoll\'e--Bonami Weights}

\author{Weijie Wang\\[0.5em]
\small School of Education, Huaibei Institute of Technology, China\\
\small\href{mailto:wangwj5212026@163.com}{wangwj5212026@163.com}}

\date{}

\begin{document}

\maketitle

\begin{abstract}
Let \(w\) be a Békollé–Bonami \(B_2\) weight on the unit disc with bounded hyperbolic oscillation. We characterize the simultaneous boundedness and compactness of the Hankel operators \(H_f\) and \(H_{\bar f}\) from \(A^2(w)\) to \(L^2(w)\) in terms of the classical BMO and VMO spaces in the Bergman metric, respectively. We also establish a two-sided estimate for their essential norms.
\end{abstract}

\medskip

\section{Introduction and main results}
\subsection{Weighted Bergman spaces}
Let $H(\mathbb{D})$ denote the space of analytic functions on the unit disc $\mathbb{D}=\{z\in\mathbb{C}:|z|<1\}$.
A function $\omega: \mathbb{D} \rightarrow [0,\infty)$, integrable over the
unit disc $\mathbb{D}$, is called a weight.  The weighted Lebesgue space $L^2(\omega)$
consists of all complex-valued measurable functions  $f$ on $\mathbb{D}$ such that
\[
\|f\|_{L^2(\omega)}=\left(\int_{\mathbb{D}} |f(z)|^2 \omega(z)\,dA(z)\right)^{1/2}<\infty,
\]
where $dA(z)=dx\,dy/\pi$ is the normalized Lebesgue area measure on $\mathbb{D}$. The weighted Bergman space $A^2(\omega)$ is defined by
\[
A^2(\omega)=L^2(\omega)\cap H(\mathbb{D}).
\]
\subsection{B\'ekoll\'e--Bonami weights}
For an arc $I\subset\T$, the associated Carleson square is defined by
\[
Q_I=\{re^{it}:e^{it}\in I,\ 1-|I|<r<1\},
\]
where $|I|$ denotes the normalized arc length of $I$. A weight $w$ is called a B\'ekoll\'e--Bonami $B_{2}$-weight, denoted by $w\in B_{2}$, if 
\[
[w]_{B_{2}} =\sup_{I\subset\T} \left(\frac{1}{A(Q_I)}\int_{Q_I}w\,dA\right)\left(\frac{1}{A(Q_I)}\int_{Q_I}w^{-1}\,dA\right)<\infty.
\]
B\'ekoll\'e--Bonami $B_{2}$ weights play a crucial role in the study of the Bergman projection
\[
 Pf(z)=\int_{\D}\frac{f(\zeta)}{(1-z\bar\zeta)^{2}}\,dA(\zeta)
\]
on the space \(L^{2}(\D,w\,dA)\). 
In 1978, B\'ekoll\'e and Bonami proved that the Bergman projection $P:L^{2}(\D,w\,dA)\rightarrow L^{2}(\D,w\,dA)$ is bounded if and only if $w\in B_{2}$; see \cite{Bekolle1982,BekolleBonami1978}.
A weight $w$ is said to have bounded hyperbolic oscillation if there exists a constant $C(w)$ such that
\begin{equation}\label{eq:bho}
 \abs{\log w(z)-\log w(\zeta)}\le C(w)\bigl(1+\beta(z,\zeta)\bigr),\qquad z,\zeta\in\D,
\end{equation}
where $\beta$ denotes the hyperbolic distance. Condition \eqref{eq:bho} implies that $w$ is comparable on each fixed Bergman ball and, together with $w\in B_2$, yields a reverse H\"older inequality and self-improvement properties; see \cite{AlemanPottReguera2019,LimaniNicolau2023}.

\subsection{Hankel operators}
 Given a function \(f \in L^2(\omega)\), the Hankel operator \(H_f\) with symbol \(f\) is
\[
H_f = (I - P)M_f,
\]
where \(M_f\) denotes the operator of multiplication by \(f\). The boundedness of Hankel operators on Bergman spaces has been studied extensively over the past several decades. 
For analytic $f$, Axler characterized the boundedness of $H_{\bar f}$ on the classical Bergman space in terms of the Bloch space \cite{Axler1986}. 
For general measurable symbols, the classical unweighted theory identifies the simultaneous boundedness of $H_f$ and $H_{\bar f}$ with mean oscillation measured in the Bergman metric; see \cite{BekolleBergerCoburnZhu1990,Zhu1992}. 
Mean oscillation characterizations of Hankel operators
were obtained for standard weighted Bergman spaces
in \cite{PauZhaoZhu2016} and for radial
B\'ekoll\'e--Bonami weights in
\cite{PelaezPeralaRattya2020}.

More recently, Hu, Li and Wagner \cite{HuLiWagner2026} studied the boundedness and compactness of Bergman projection commutators in the two-weight setting, including single-weight estimates for general symbols. The connection with Hankel operators is given by the identity
\[
[M_f,P]=H_fP-(H_{\bar f}P)^*,
\]
valid on a common domain, where $[M_f,P]=M_fP-PM_f$ and the adjoint is taken with respect to the unweighted $L^2$ pairing. Thus, in the weighted setting, the two Hankel operators associated with the commutator act on $A^2(w)$ and $A^2(w^{-1})$, respectively; see the proof of \cite[Theorem~1.12]{HuLiWagner2026}.

Unlike the radial setting considered in \cite{PelaezPeralaRattya2020}, we do not require the weight to be radial. While the results in \cite{HuLiWagner2026} concern Bergman projection commutators, we focus on the simultaneous boundedness and compactness of the Hankel operators $H_f$ and $H_{\bar f}$ on the same weighted space. Our characterizations are given in terms of the classical, unweighted mean oscillation in the Bergman metric. We also obtain a two-sided essential norm estimate.

\subsection{Main results}
For \(a\in\mathbb D\) and \(0<r<1\), set
\[
\varphi_a(z)=\frac{a-z}{1-\overline a z},\qquad\Delta(a,r)=\{z\in\mathbb D:|\varphi_a(z)|<r\}.
\]
Thus \(\Delta(a,r)\) is the pseudohyperbolic disc centered at \(a\) with radius \(r\). For a locally integrable function $f$ on the unit disc, define its local mean by
\[
f_{\Delta(a,r)}=\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}f\,dA.
\]
If $f$ is locally square integrable with respect to area measure, define its mean oscillation at $a$ in the Bergman metric by
\[
\operatorname{MO}_r(f)(a)=\left(\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-f_{\Delta(a,r)}|^2\,dA\right)^{1/2}.
\]
The space \(\mathrm{BMO}_{\beta}\) consists of those functions \(f\in L^2(\mathbb D)\) for which
\begin{equation}\label{eq:bmo}
\|f\|_{\mathrm{BMO}_{\beta}}
=
\sup_{a\in\mathbb D}\operatorname{MO}_r(f)(a)
<\infty.
\end{equation}
Different choices of $r\in(0,1)$ give equivalent seminorms. Hence the subscript $r$ will usually be omitted.
Our first main result characterizes the simultaneous boundedness of \(H_f\) and \(H_{\overline f}\).

\begin{theorem}\label{thm:main}
Let $w\in B_{2}$ be a weight with bounded hyperbolic oscillation. Then the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $H_f,H_{\bar f}:A^{2}(w)\to L^{2}(w)$ are both bounded;
 \item $f\in\BMOtwo$.
\end{enumerate}
Moreover,
\begin{equation}
 \norm{f}_{\BMOtwo}\asymp\norm{H_f}_{A^{2}(w)\to L^{2}(w)}+\norm{H_{\bar f}}_{A^{2}(w)\to L^{2}(w)}.\label{eq:normequiv}
\end{equation}
\end{theorem}

To describe the corresponding compactness criterion, let \(\mathrm{VMO}_{\beta}\) denote the subspace of \(\mathrm{BMO}_{\beta}\) consisting of functions \(f\) such that
\[
\operatorname{MO}_r(f)(a)\longrightarrow 0
\qquad\text{as }|a|\to1.
\]
For a bounded operator \(T:A^2(w)\to L^2(w)\), its essential norm is
\[
\|T\|_{\mathrm e}
=
\inf\bigl\{
\|T-K\|:
K:A^2(w)\to L^2(w)\text{ is compact}
\bigr\}.
\]

The corresponding compactness criterion and essential norm estimate are given below.

\begin{theorem}\label{thm:main2}
Let $w\in B_2$ be a weight with bounded hyperbolic oscillation.
Then the following are equivalent:
\begin{itemize}
    \item[(i)] $H_f,H_{\bar f}:A^2(w)\to L^2(w)$ are both compact;
    \item[(ii)] $f\in\mathrm{VMO}_{\beta}$.
\end{itemize}
Moreover, if $f\in\mathrm{BMO}_{\beta}$, then
\begin{equation}\label{eq:essential-norm}
    \|H_f\|_e+\|H_{\bar f}\|_e
    \asymp
    \limsup_{|a|\to1}\mathrm{MO}_r(f)(a).
\end{equation}
\end{theorem}

We write $X\lesssim Y$ if $X\le CY$ for an implicit constant $C>0$,
and $X\asymp Y$ if both $X\lesssim Y$ and $Y\lesssim X$. All implicit constants may depend on the weight and fixed hyperbolic radii.

\section{Preliminaries}

We first record some estimates for pseudohyperbolic discs. For \(a\in\mathbb D\) and \(0<r<1\), the disc \(\Delta(a,r)\) has Euclidean center and radius
\[
\frac{(1-r^2)a}{1-r^2|a|^2}\qquad\text{and}\qquad\frac{r(1-|a|^2)}{1-r^2|a|^2},
\]
respectively. Hence, for each fixed \(r\in(0,1)\),
\begin{equation}\label{eq:disc-estimates}
A(\Delta(a,r))\asymp(1-|a|^2)^2,\qquad|1-\overline a z|\asymp1-|a|^2,\quad z\in\Delta(a,r).
\end{equation}
The regularity assumption \eqref{eq:bho} also yields
\begin{equation}\label{eq:local-weight}
w(z)\asymp w(a),\qquad z\in\Delta(a,r).
\end{equation}
For $a\in\mathbb D$, let
\[
K_a(z)=\frac{1-|a|^2}{(1-\overline a z)^2}
\]
be the normalized reproducing kernel of $A^2$.
We have the following weighted norm estimate.

\begin{lemma}\label{lem:2.1}
 Let \(w\in B_2\) be a weight with bounded hyperbolic oscillation. Then
\[
\|K_a\|_{L^{2}(w)}
\asymp w(a),
\qquad a\in\mathbb D.
\]
\end{lemma}

\begin{proof}
Fix \(r\in(0,1)\). By \eqref{eq:disc-estimates} and \eqref{eq:local-weight},
\[
\begin{aligned}
\int_{\mathbb D}|K_a(z)|^2w(z)\,dA(z)
&\ge\int_{\Delta(a,r)}|K_a(z)|^2w(z)\,dA(z)\\
&\asymp\frac{w(a)A(\Delta(a,r))}{(1-|a|^2)^2}\\
&\asymp w(a).
\end{aligned}
\]
The upper estimate follows from \cite[Lemma~2.1]{LimaniNicolau2023}.
\end{proof}

\begin{lemma}\label{lem:rh}
 Let \(w\in B_2\) be a weight with bounded hyperbolic oscillation. There exist \(s>1\) and \(C_w>0\) such that
\begin{equation}
\left(\frac{1}{A(Q)}\int_Q w^s\,dA\right)^{1/s} \le\frac{C_w}{A(Q)}\int_Q w\,dA
\end{equation}
for every Carleson square \(Q\).
\end{lemma}
\begin{proof}
 This is the reverse Hölder inequality for regular Békollé–Bonami weights; see \cite[Theorem~1.7]{AlemanPottReguera2019}. 
\end{proof}

Fix $r_0\in(0,1)$. For measurable functions $u$ and $v$ on $\D$, set
\[
\norm{u}_{\BO}=\sup_{a\in\D}\esssup_{z,\zeta\in\Delta(a,r_0)}|u(z)-u(\zeta)|,\qquad
\norm{v}_{\BA}=\sup_{a\in\D}\left(\frac{1}{A(\Delta(a,r_0))}\int_{\Delta(a,r_0)}|v|^2\,dA\right)^{1/2}.
\]
Let $\BO$ and $\BA$ denote the spaces of functions for which the corresponding quantities are finite. Different choices of $r_0$ yield equivalent seminorms on $\BO$ and equivalent norms on $\BA$. For continuous $u$, membership in $\BO$ is equivalent to the estimate
\[
|u(z)-u(\zeta)|
\le C\bigl(1+\beta(z,\zeta)\bigr),
\qquad z,\zeta\in\D,
\]
for some constant $C>0$; see \cite[Lemma~2]{Zhu1992}.

The following decomposition will be used in the proof of sufficiency.

\begin{proposition}\label{prop:decomp}
Let $f\in L^2(\D)$. Then $f\in\BMOtwo$ if and only if
$f=u+v$ for some $u\in\BO$ and $v\in\BA$. Moreover,
\begin{equation}\label{eq:decompnorm}
\norm{f}_{\BMOtwo}
\asymp
\inf_{\substack{f=u+v\\u\in\BO,\ v\in\BA}}
\bigl(\norm{u}_{\BO}+\norm{v}_{\BA}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
See \cite[Theorem~5]{Zhu1992} and
\cite[Section~8.1]{Zhu2007}.
\end{proof}

\section{Boundedness of Hankel operators}
We first establish two estimates for Hankel operators with symbols in BA and BO, respectively.
\begin{lemma}\label{lem:ba}
Let \(w\in B_2\) be a weight with bounded hyperbolic oscillation. If \(v\in\mathrm{BA}\), then both Hankel operators \(H_v,H_{\bar v}:A^2(w)\rightarrow L^2(w)\) are bounded and satisfy
\begin{equation}
 \norm{H_v}+\norm{H_{\bar v}}\lesssim \norm{v}_{\BA}.\label{eq:ba-estimate}
\end{equation}
\end{lemma}

\begin{proof}
Choose a Bergman lattice \(\{a_j\}\) and a measurable partition \(\mathbb D=\bigcup_j E_j\) such that \(E_j\subset\Delta(a_j,r_0)\). Fix \(R_0\in(r_0,1)\) so that the discs \(\Delta(a_j,R_0)\) have bounded overlap. For \(g\in A^2(w)\), the submean inequality gives
\[
\sup_{z\in\Delta(a_j,r_0)}|g(z)|^2\lesssim\frac{1}{A(\Delta(a_j,R_0))}\int_{\Delta(a_j,R_0)}|g|^2\,dA.
\]
Together with the local comparability of \(w\) and the definition of \(\mathrm{BA}\), this yields
\[
\begin{aligned}
\int_{\mathbb D}|vg|^2w\,dA
&=\sum_j\int_{E_j}|vg|^2w\,dA\\
&\lesssim\sum_j w(a_j)\sup_{z\in\Delta(a_j,r_0)}|g(z)|^2\int_{\Delta(a_j,r_0)}|v|^2\,dA\\
&\lesssim\|v\|_{\mathrm{BA}}^2\sum_j w(a_j)\int_{\Delta(a_j,R_0)}|g|^2\,dA\\
&\lesssim\|v\|_{\mathrm{BA}}^2\sum_j\int_{\Delta(a_j,R_0)}|g|^2w\,dA\\
&\lesssim\|v\|_{\mathrm{BA}}^2\|g\|_{A^2(w)}^2.
\end{aligned}
\]
Since \(P\) is bounded on \(L^2(w)\), it follows that
\[
\|H_vg\|_{L^2(w)}=\|(I-P)(vg)\|_{L^2(w)}\lesssim \|vg\|_{L^2(w)}\lesssim \|v\|_{\mathrm{BA}}\|g\|_{A^2(w)}.
\]
The same estimate applies to $\bar v$, proving \eqref{eq:ba-estimate}.
\end{proof}

\begin{lemma}\label{lem:bo}
Let \(w\in B_2\) be a weight with bounded hyperbolic oscillation. If $u\in\BO$, then both Hankel operators \(H_u,H_{\bar u}:A^2(w)\rightarrow L^2(w)\) are bounded and satisfy
\begin{equation}
 \norm{H_u}+\norm{H_{\bar u}}\lesssim \norm{u}_{\BO}.\label{eq:bo-estimate}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:rh}, choose \(s>1\) such that both \(w\) and \(w^{-1}\) satisfy the reverse Hölder inequality with exponent \(s\). Put \(s'=s/(s-1)\), and choose
\[
0<\delta<\frac1{2s'},\qquad \alpha=-2\delta.
\]
Write \(dA_\alpha(z)=(1-|z|^2)^\alpha\,dA(z)\) and \(A_\alpha(Q_I)=\int_{Q_I}dA_\alpha\). Since \(A_\alpha(Q_I)\asymp |I|^\alpha A(Q_I)\), Hölder’s inequality gives
\[
\begin{aligned}
\frac{1}{A_\alpha(Q_I)}\int_{Q_I}w\,dA_\alpha
&\lesssim\left(\frac{1}{A(Q_I)}\int_{Q_I}w^s\,dA\right)^{1/s}\\
&\quad\times\left(\frac{1}{A(Q_I)}\int_{Q_I}\left(\frac{1-|z|^2}{|I|}\right)^{\alpha s'}\,dA(z)\right)^{1/s'}\\
&\lesssim \frac{1}{A(Q_I)}\int_{Q_I}w\,dA.
\end{aligned}
\]
Here the last step follows from the reverse Hölder inequality and \(\alpha s'>-1\). The same estimate holds for \(w^{-1}\). Combining these estimates with the \(B_2\) condition yields
\[
\left(\frac{1}{A_\alpha(Q_I)}\int_{Q_I}w\,dA_\alpha\right)\left(\frac{1}{A_\alpha(Q_I)}\int_{Q_I}w^{-1}\,dA_\alpha\right)\lesssim  1.
\]
Thus \(w\in B_2(dA_\alpha)\). By the Békollé–Bonami theorem \cite{Bekolle1982,BekolleBonami1978}, the positive Bergman operator
\[
P_\alpha^+F(z)=\int_{\mathbb D}\frac{F(\zeta)}{|1-\bar\zeta z|^{2+\alpha}}\,dA_\alpha(\zeta)
\]
is bounded on \(L^2(w\,dA_\alpha)\).
On the other hand,
\[
\begin{aligned}
1+\beta(z,\zeta)
\lesssim\bigl(1-\rho(z,\zeta)^{2}\bigr)^{-\delta}=\frac{|1-z\bar\zeta|^{2\delta}}{(1-|z|^2)^\delta (1-|\zeta|^2)^\delta}.
\end{aligned}
\]
Using the oscillation estimate for $u\in\BO$ and
$\alpha=-2\delta$, we obtain, for every analytic polynomial $g$,
\[
\begin{aligned}
|H_ug(z)|
&\le\int_{\mathbb D}\frac{|u(z)-u(\zeta)|\,|g(\zeta)|}{|1-\bar\zeta z|^2}\,dA(\zeta)\\
&\lesssim\norm{u}_{\BO}(1-|z|^2)^{-\delta}P_\alpha^+\bigl((1-|\cdot|^2)^\delta|g|\bigr)(z).
\end{aligned}
\]
Since $(1-|z|^2)^{-2\delta}\,dA(z)=dA_\alpha(z)$,
the boundedness of $P_\alpha^+$ gives
\[
\begin{aligned}
\norm{H_ug}_{L^2(w)}
&\lesssim\norm{u}_{\BO}\left\|P_\alpha^+\bigl((1-|\cdot|^2)^\delta|g|\bigr)\right\|_{L^2(w\,dA_\alpha)}\\
&\lesssim\norm{u}_{\BO}\left\|(1-|\cdot|^2)^\delta g\right\|_{L^2(w\,dA_\alpha)}\\
&=\norm{u}_{\BO}\norm{g}_{A^2(w)}.
\end{aligned}
\]
By density, this estimate extends to all $g\in A^2(w)$.
Applying the same argument to $\bar u$ proves \eqref{eq:bo-estimate}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first prove necessity. Suppose that both \(H_f\) and \(H_{\bar f}\) are bounded from \(A^2(w)\) into \(L^2(w)\).
Fix \(0<r<1\). For \(a\in\mathbb D\), let \(k_a=K_a/\|K_a\|_{A^2(w)}\) and define
\[
h=P(fk_a)/k_a, \qquad g=P(\bar f k_a)/k_a.
\]
Since $k_a$ is bounded and zero-free on $\mathbb D$,
the functions $h$ and $g$ are well defined and analytic.
By Lemma~\ref{lem:2.1} and \eqref{eq:disc-estimates}--\eqref{eq:local-weight},
\[
\begin{aligned}
\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-h|^2\,dA
&\lesssim \int_{\Delta(a,r)}|f-h|^2|k_a|^2w\,dA\\
&\le \|H_fk_a\|_{L^2(w)}^2\\
&\le \|H_f\|^2.
\end{aligned}
\]
Similarly,
\[
\begin{aligned}
\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-\bar g|^2\,dA
&\lesssim \int_{\Delta(a,r)}|f-\bar g|^2|k_a|^2w\,dA\\
&\le \|H_{\bar f}k_a\|_{L^2(w)}^2\\
&\le \|H_{\bar f}\|^2.
\end{aligned}
\]
Let $c_a$ be the Euclidean center of $\Delta(a,r)$. The function $(h-h(c_a))(\overline{h(c_a)}-g)$ is analytic and vanishes
at $c_a$. Thus the area mean-value property gives
\[
\int_{\Delta(a,r)}(h-h(c_a))(\overline{h(c_a)}-g)\,dA=0.
\]
Thus \(h-h(c_a)\) and \(h(c_a)-\bar g\) are orthogonal in \(L^2(\Delta(a,r),dA)\). Together with the minimizing property of \(f_{\Delta(a,r)}\) and the triangle inequality, this gives
\begin{equation}\label{eq:mo-kernel-estimate}
\begin{aligned}
\operatorname{MO}_r(f)(a)
&\le\left(\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-h(c_a)|^2\,dA\right)^{1/2}\\
&\le2\left(\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-h|^2\,dA\right)^{1/2}+\left(\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-\bar g|^2\,dA\right)^{1/2}\\
&\lesssim \|H_fk_{a}\|_{L^{2}(\omega)}+\|H_{\bar f}k_{a}\|_{L^{2}(\omega)} .
\end{aligned}
\end{equation}
Taking the supremum over \(a\in\mathbb D\), we obtain
\[
\|f\|_{\mathrm{BMO}_\beta}\lesssim\|H_f\|+\|H_{\bar f}\|.
\]
Conversely, suppose that \(f\in\mathrm{BMO}_\beta\). By Proposition~\ref{prop:decomp}, write \(f=u+v\), where \(u\in\mathrm{BO}\), \(v\in\mathrm{BA}\), and
\[
\|u\|_{\mathrm{BO}}+\|v\|_{\mathrm{BA}} \lesssim \|f\|_{\mathrm{BMO}_{\beta}}.
\]
It follows from Lemmas~\ref{lem:ba} and \ref{lem:bo} that
\[
\begin{aligned}
\|H_f\|+\|H_{\bar f}\|
&\le \|H_u\|+\|H_{\bar u}\|+\|H_v\|+\|H_{\bar v}\|\\
&\lesssim \|u\|_{\mathrm{BO}}+\|v\|_{\mathrm{BA}}\\
&\lesssim \|f\|_{\mathrm{BMO}_{\beta}}.
\end{aligned}
\]

\end{proof}

\section{Essential norms and compactness}
To estimate the essential norms of Hankel operators, we need a refinement of the decomposition in Proposition~\ref{prop:decomp} that provides pointwise control in terms of the local mean oscillation.
\begin{lemma}\label{lem:smooth-decomp}
 Fix \(0<r<1\). There exists \(r_1\in(0,r)\) such that every \(f\in L_{\mathrm{loc}}^2(\mathbb D)\) admits a decomposition \(f=u+v\), where \(u\in C^\infty(\mathbb D)\) and
\[
(1-|a|^2)|\nabla u(a)|+\left(\frac{1}{A(\Delta(a,r_{1}))}\int_{\Delta(a,r_1)}|v|^2\,dA\right)^{1/2}\lesssim\operatorname{MO}_r(f)(a),\qquad a\in\mathbb D.
\]
\end{lemma}

\begin{proof}
Choose \(r_1\in(0,r)\) so that \(2r_1/(1+r_1^2)<r\). Then \(\Delta(z,r_1)\subset\Delta(a,r)\) whenever \(z\in\Delta(a,r_1)\). Let \(\psi\) be a nonnegative smooth function on \([0,\infty)\), supported in \([0,r_1^2)\), 
with \(\int_{\mathbb D}\psi(|z|^2)\,d\lambda(z)=1\), where \(d\lambda(z)=(1-|z|^2)^{-2}\,dA(z)\). Define
\[
u(a)=\int_{\mathbb D}f(z)\psi(|\varphi_a(z)|^2)\,d\lambda(z),\qquad v=f-u.
\]
Clearly, \(u\in C^\infty(\mathbb D)\), since the kernels and their derivatives are locally supported in compact subsets of \(\mathbb D\). By the invariance of \(d\lambda\),
\[
\int_{\mathbb D}\psi(|\varphi_a(z)|^2)\,d\lambda(z)=1,\qquad\int_{\mathbb D}\nabla_a\psi(|\varphi_a(z)|^2)\,d\lambda(z)=0.
\]
Moreover, direct differentiation gives
\[
\left|\nabla_a|\varphi_a(z)|^2\right|=\frac{2|\varphi_a(z)|(1-|\varphi_a(z)|^2)}{1-|a|^2}.
\]
Using these identities and \eqref{eq:disc-estimates}, we obtain
\[
\begin{aligned}
(1-|a|^2)|\nabla u(a)|
&=(1-|a|^2)\left|\int_{\mathbb D}\bigl(f(z)-f_{\Delta(a,r)}\bigr)\nabla_a\psi(|\varphi_a(z)|^2)\,d\lambda(z)\right|\\
&\lesssim \int_{\Delta(a,r_1)}|f-f_{\Delta(a,r)}|\,d\lambda\\
&\lesssim \frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-f_{\Delta(a,r)}|\,dA\\
&\le \operatorname{MO}_r(f)(a).
\end{aligned}
\]
Similarly, since \(\Delta(z,r_1)\subset\Delta(a,r)\) for \(z\in\Delta(a,r_1)\),
\[
\begin{aligned}
|u(z)-f_{\Delta(a,r)}|
&=\left|\int_{\Delta(z,r_1)}\bigl(f(\xi)-f_{\Delta(a,r)}\bigr)\psi(|\varphi_z(\xi)|^2)\,d\lambda(\xi)\right|\\
&\lesssim\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-f_{\Delta(a,r)}|\,dA\\
&\le \operatorname{MO}_r(f)(a),
\end{aligned}
\]
Consequently, 
\[
\begin{aligned}
\frac{1}{A(\Delta(a,r_1))}\int_{\Delta(a,r_1)}|v|^2\,dA
&\lesssim\frac{1}{A(\Delta(a,r))}\int_{\Delta(a,r)}|f-f_{\Delta(a,r)}|^2\,dA+\sup_{z\in\Delta(a,r_1)}|u(z)-f_{\Delta(a,r)}|^2\\
&\lesssim \mathrm{MO}_r(f)(a)^2.
\end{aligned}
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
Fix $r_0\in(0,1)$. We first prove the lower estimate.
By Lemma~\ref{lem:2.1} and \eqref{eq:disc-estimates}--\eqref{eq:local-weight}, for each
$t\in(0,1)$,
\[
\begin{aligned}
\sup_{|z|\leq t}|k_a(z)|^2
&\lesssim\frac{(1-|a|^2)^2}{(1-t)^4w(a)}\\
&\asymp\frac{1}{(1-t)^4}\int_{\Delta(a,r_0)}w^{-1}\,dA\longrightarrow 0
\end{aligned}
\]
as \(|a|\to1\). Since \(k_a\to 0\) uniformly on compact subsets of \(\mathbb D\) and \(\|k_a\|_{A^2(w)}=1\), we have \(k_a\to 0\) weakly in \(A^2(w)\). For any compact operators \(K_1,K_2:A^2(w)\to L^2(w)\), \eqref{eq:mo-kernel-estimate} yields
\[
\begin{aligned}
\limsup_{|a|\to1}\operatorname{MO}_{r_0}(f)(a)
&\lesssim \limsup_{|a|\to1}\left(\|(H_f-K_1)k_a\|_{L^2(w)}+\|(H_{\bar f}-K_2)k_a\|_{L^2(w)}\right)\\
&\le \|H_f-K_1\|+\|H_{\bar f}-K_2\|.
\end{aligned}
\]
Taking the infimum over \(K_1\) and \(K_2\), we obtain
\[
\limsup_{|a|\to1}\operatorname{MO}_{r_0}(f)(a)
\lesssim 
\|H_f\|_{\mathrm e}+\|H_{\bar f}\|_{\mathrm e}.
\]
For the upper estimate, apply Lemma~\ref{lem:smooth-decomp} to write \(f=u+v\), where \(u\in C^\infty(\mathbb D)\) and, for some \(r_1\in(0,r_0)\),
\begin{equation}\label{eq:smooth-decomp-estimate}
(1-|a|^2)|\nabla u(a)|+\left(\frac{1}{A(\Delta(a,r_1))}\int_{\Delta(a,r_1)}|v|^2\,dA\right)^{1/2}\lesssim \operatorname{MO}_{r_0}(f)(a).
\end{equation}
Integration along a hyperbolic geodesic $\gamma$ joining $a$ to $z$ gives
\begin{equation}\label{eq:geodesic-estimate}
\begin{aligned}
|u(z)-u(a)|
&\le\int_0^1|\nabla u(\gamma(t))|\,|\gamma'(t)|\,dt\\
&\le\left(\sup_{\xi\in\gamma}(1-|\xi|^2)|\nabla u(\xi)|\right)\int_0^1\frac{|\gamma'(t)|}{1-|\gamma(t)|^2}\,dt\\
&\le\beta(a,z)\sup_{\xi\in\mathbb D}(1-|\xi|^2)|\nabla u(\xi)|.
\end{aligned}
\end{equation}
For $R>1$, choose a real-valued function $\chi_R\in C_c^\infty(\mathbb D)$ satisfying
\[
\begin{aligned}
0\le\chi_R\le1, \qquad \chi_R(z)=1\ \text{if }\beta(0,z)\le R, \qquad  (1-|z|^2)|\nabla\chi_R(z)|\lesssim 1/\beta(0,z).
\end{aligned}
\]
By \eqref{eq:geodesic-estimate}, the product rule, and the properties of \(\chi_R\),
\[
\begin{aligned}
\|(1-\chi_R)u\|_{\mathrm{BO}}
&\lesssim\sup_{z\in\mathbb D}(1-|z|^2)|\nabla((1-\chi_R)u)(z)|\\
&\lesssim\sup_{\beta(0,z)\ge R}(1-|z|^2)|\nabla u(z)|+\sup_{\beta(0,z)\ge R}\frac{|u(z)|}{\beta(0,z)}.
\end{aligned}
\]
Letting \(R\to\infty\) and using \eqref{eq:smooth-decomp-estimate} and \eqref{eq:geodesic-estimate}, we obtain
\begin{equation}\label{eq:cutoff-bo-tail}
\limsup_{R\to\infty}\|(1-\chi_R)u\|_{\mathrm{BO}}
\lesssim
\limsup_{|a|\to1}\operatorname{MO}_{r_0}(f)(a).
\end{equation}
Fix \(t\in(0,1)\). If \(R\ge\beta(0,t)+\beta(0,r_1)\), the hyperbolic triangle inequality implies that \(\chi_R=1\) on \(\Delta(a,r_1)\) whenever \(|a|\le t\). Hence, with radius \(r_1\) in the BA norm,
\[
\begin{aligned}
\|(1-\chi_R)v\|_{\mathrm{BA}}
&=\sup_{|a|>t}\left(\frac{1}{A(\Delta(a,r_1))}\int_{\Delta(a,r_1)}|(1-\chi_R)v|^2\,dA\right)^{1/2}\\
&\le\sup_{|a|>t}\left(\frac{1}{A(\Delta(a,r_1))}\int_{\Delta(a,r_1)}|v|^2\,dA\right)^{1/2}\\
&\lesssim\sup_{|a|>t}\operatorname{MO}_{r_0}(f)(a).
\end{aligned}
\]
Letting $R\to\infty$ and then $t\to1$ gives
\begin{equation}\label{eq:cutoff-tail}
\limsup_{R\to\infty}\|(1-\chi_R)v\|_{\mathrm{BA}}\lesssim\limsup_{|a|\to1}\operatorname{MO}_{r_0}(f)(a).
\end{equation}
Let $f_R=\chi_Rf$. Since $f_R\in L^2(w)$ has compact support in $\mathbb D$, both $H_{f_R}$ and $H_{\overline{f_R}}$ are compact.
Finally, Lemmas~\ref{lem:ba} and \ref{lem:bo} give
\[
\begin{aligned}
\|H_f\|_{\mathrm e}+\|H_{\bar f}\|_{\mathrm e}
&\le\|H_f-H_{f_R}\|+\|H_{\bar f}-H_{\overline{f_R}}\|\\
&=\|H_{f-f_R}\|+\|H_{\overline{f-f_R}}\|\\
&\lesssim\|(1-\chi_R)u\|_{\mathrm{BO}}+\|(1-\chi_R)v\|_{\mathrm{BA}}.
\end{aligned}
\]
Taking the upper limit as $R\to\infty$ and using
\eqref{eq:cutoff-bo-tail} and \eqref{eq:cutoff-tail} proves the upper estimate.
\end{proof}

\section*{Declarations}

\noindent\textbf{Conflict of interest.} The author declares that there is no conflict of interest.

\medskip
\noindent\textbf{Data availability.} No datasets were generated or analysed during this study.

\medskip
\noindent\textbf{Use of Generative-AI tools declaration.} The author used ChatGPT to assist with English-language editing and \LaTeX{} formatting of the manuscript. The author takes full responsibility for the content of the manuscript.

\end{document}